\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Lifting groups of isometries of Banach spaces to permutations of countable sets},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\Iso}{\operatorname{Iso}}
\newcommand{\Homeo}{\operatorname{Homeo}}

\begin{document}
\title[Lifting groups of isometries]{Lifting groups of isometries of Banach spaces to permutations of countable sets}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 28, 2026}
\thanks{\textbf{AI disclosure.} AI systems generated the mathematics, proofs and \LaTeX{} source under the contributor's supervision.
OpenAI Codex derived the countable index criterion, the reflexive case, the row shifts and the abelian example in a more special setting.
Anthropic's Claude wrote the first draft and obtained the results on Polish groups, large orbits, nets and $L$-embedded spaces, and the planar construction.
Codex reviewed the draft, treated continuous lifts, improved the bound for nets, proved sharpness on the line and supplied the Lean proofs.
Both systems searched the literature.
The paper has not been independently refereed.}

\begin{abstract}
    Let $\Gamma$ be a group of surjective linear isometries of a separable real Banach space $B$, and let $X$ be a countable dense subset of $B$.
    We ask when $\Gamma$ acts on $X$ by permutations uniformly close to the given isometries.
    A finite uniform error can always be made arbitrarily small by changing the action.
    Such actions exist precisely when, for every vector and every positive tolerance, some subgroup of countable index moves that vector by at most the given tolerance.
    For groups closed in the strong operator topology this is equivalent to being non-archimedean, and the actions can then be chosen continuous.
    A nonmeager orbit in the unit sphere rules out such actions in dimension at least two.
    In reflexive and in $L$-embedded spaces the criterion is equivalent to the existence of a countable dense invariant set.
    We give a counterexample in a space isomorphic to $c_0$.
    If the distances on $X$ are changed by at most $\varepsilon$, the infimum of the resulting distance errors over all lifts of a liftable group is at most $2\varepsilon$.
    This bound is sharp already for reflection on the real line.
\end{abstract}

\maketitle

\section{Introduction}

Let $B\ne0$ be a separable real Banach space.
By an isometry of $B$ we mean here a surjective linear isometry, and $\Iso(B)$ is the group of all isometries.
Let $\Gamma$ be a subgroup of $\Iso(B)$.
A countable dense set $X\subset B$ is usually not invariant under $\Gamma$, but each single $g\in\Gamma$ is uniformly close to a permutation of $X$.
We ask whether the permutations can be chosen so that they form an action of $\Gamma$ with one bound on the error for all its elements.

It is convenient to consider a countable set $X$ with a map $F:X\to B$.
A \emph{lift} of $\Gamma$ to $(X,F)$ is an action $\pi$ of $\Gamma$ on $X$ by permutations with
$$
    b(\pi)=\sup_{g\in\Gamma,\,x\in X}\|F(\pi(g)x)-gF(x)\|<\infty .
$$
No topology on $\Gamma$ is used in this definition, and nothing is assumed about the continuity of $\pi$.
For $r\ge0$ we say that $F(X)$ is an \emph{$r$-net} if for every $v\in B$ there is $x\in X$ with $\|F(x)-v\|\le r$.

\begin{theorem}\label{thm:main}
    Let $X$ be countable, $F:X\to B$ and $\Gamma\subset\Iso(B)$ a subgroup.
    If $F(X)$ is dense, the following are equivalent.
    \begin{enumerate}
        \item[(a)] There is a lift of $\Gamma$ to $(X,F)$.
        \item[(b)] For every $\eta>0$ there is a lift $\pi$ with $b(\pi)<\eta$.
        \item[(c)] For all $v\in B$ and $\delta>0$ there is a subgroup $H\subset\Gamma$ of countable index with $\|hv-v\|\le\delta$ for $h\in H$.
    \end{enumerate}
    In the dense case, if $F(o)=0$ for some $o\in X$, the lifts in \textup{(b)} can be chosen to fix $o$.
    If $\dim B=\infty$ and $F(X)$ is an $r$-net for some $r>0$, then \textup{(a)} and \textup{(c)} are still equivalent.
    In this case \textup{(c)} gives a lift with $b(\pi)<4r+\eta$ for each $\eta>0$.
\end{theorem}

Here and below countable index means finite or countably infinite index.
Condition (c) does not depend on $X$ and $F$.
So we may say that $\Gamma$ \emph{is liftable} if it holds.
Every countable group is liftable, and subgroups of liftable groups are liftable.
For locally finite nets in finite dimension the situation is different, see Proposition \ref{prop:finite}.

We equip $\Iso(B)$ with the strong operator topology and the group $\operatorname{Sym}(X)$ of permutations of $X$ with the topology of pointwise convergence on the discrete set $X$.
Both groups are Polish.
A topological group is \emph{non-archimedean} if the open subgroups form a neighbourhood base at the identity.
Among Polish groups these are precisely the groups topologically isomorphic to closed subgroups of $S_\infty=\operatorname{Sym}(\N)$ \cite[Theorem 1.5.1]{BeKe1996}.

\begin{theorem}\label{thm:polish}
    Under the dense image assumption of Theorem \ref{thm:main}, a continuous lift exists if and only if $\Gamma$ is non-archimedean.
    In that case there are continuous lifts with arbitrarily small error.
    Each continuous lift is a topological embedding.

    If $\Gamma$ is closed in $\Iso(B)$, the existence of any lift implies the existence of a continuous lift.
    In this case the image of every continuous lift is closed.
\end{theorem}

A group admitting a faithful action on a countable set is called \emph{countably representable}.
By Kallman's theorem \cite[Theorem 1]{Ka2000Perm} this holds, for example, for $SO(3)$.
More generally, Monod and Thom \cite[Corollary B]{MoTh2026} prove countable representability for every locally compact second countable group.
The uniform approximation requirement puts a further restriction on the action.
For instance, $SO(3)$ is connected and nontrivial, so it has no lift to a countable dense subset of $\R^3$.
We discuss other examples in Section \ref{sec:polish}.
The next result does not require that $\Gamma$ is closed.

\begin{theorem}\label{thm:large}
    Let $\dim B\ge2$ and assume that some orbit of $\Gamma$ in the unit sphere of $B$ is nonmeager in the sphere.
    Then $\Gamma$ is not liftable.
    In particular, a group which is transitive on the unit sphere is not liftable.
\end{theorem}

Mazur's rotation problem asks whether a separable Banach space with a transitive group $\Iso(B)$ is a Hilbert space, see \cite{BeRo2002}.
By Theorem \ref{thm:large} transitivity can never be seen on a countable model of $B$ with uniform errors.
Almost transitivity, meaning the density of every orbit in the sphere, is compatible with liftability.
For instance a countable strongly dense subgroup of the orthogonal group of a separable Hilbert space is liftable and almost transitive.

If there is a countable dense set $A\subset B$ with $\Gamma A=A$, then $\Gamma$ is liftable, because the stabilizers of the points of $A$ have countable index.
The converse holds in many spaces.
Recall that $B$ is \emph{$L$-embedded} if $B^{**}=B\oplus_1E$ for some subspace $E$.
The spaces $L^1(\mu)$ and the preduals of von Neumann algebras have this property.

\begin{theorem}\label{thm:fixed}
    Let $B$ be reflexive or $L$-embedded.
    Then $\Gamma$ is liftable if and only if there is a countable dense $\Gamma$-invariant subset of $B$.
\end{theorem}

In Example \ref{ex:rows} we show that this fails for a space isomorphic to $c_0$.

In the last section $X$ has its own metric.
Let $(X,d)$ be a countable metric space and let $F:X\to B$ have dense image and
\begin{equation}\label{eq:rough}
    \big|d(x,y)-\|F(x)-F(y)\|\big|\le\varepsilon\qquad(x,y\in X).
\end{equation}
For an action $\pi$ of $\Gamma$ on $X$ the distance error is
$$
    a(\pi)=\sup_{g\in\Gamma,\,x,y\in X}\big|d(\pi(g)x,\pi(g)y)-d(x,y)\big|.
$$
A lift with $b(\pi)<\eta$ has $a(\pi)<2\varepsilon+2\eta$, by the triangle inequality.
So for liftable groups the infimum of $a(\pi)$ over all lifts is at most $2\varepsilon$.
One could hope to do better, because we are free to choose among many actions.
This is not the case.

\begin{theorem}\label{thm:cost}
    For each $l\in\{1,2\}$ there are a countable dense set $X\subset\R^l$ with $X=-X$ and a metric $d$ on $X$ with
    $$
        \big|d(x,y)-|x-y|\big|\le1\qquad(x,y\in X)
    $$
    and the following property.
    Every map $f:X\to X$ with $\sup_{x\in X}|f(x)+x|<\infty$ satisfies
    $$
        \sup_{x,y\in X}\big|d(f(x),f(y))-d(x,y)\big|\ge2 .
    $$
    On the line we can take $X=\mathbb Q$.
    In the plane we can require $d(x,y)\ge1$ for all distinct $x,y$.
\end{theorem}

Hence for $\Gamma=\{I,-I\}$ and $F$ equal to the inclusion we have $\min_\pi a(\pi)=2\varepsilon$ with $\varepsilon=1$, and the minimum is attained by the action $x\mapsto-x$.
Scaling the set and the metric gives equality for every $\varepsilon>0$.
If $X$ is an abelian group, $d$ is translation invariant and $F$ is a homomorphism, then the constant $2$ can be replaced by $1$, and $1$ is optimal, see Proposition \ref{prop:abelian}.

\subsection*{Related work}
Ferenczi and Rosendal \cite{FeRo2013} use subgroups of countable index and Baire category in their study of isometry groups.
The fixed point theorem of Bader, Gelander and Monod \cite{BaGeMo2012} gives the implication from small orbits to nearby fixed points in Theorem \ref{thm:fixed}.
For the stability of a single nearisometry we use \v Semrl and V\"ais\"al\"a \cite{SeVa2003}.
Another question on dense subsets concerns step-isometries, which preserve the integer part of each distance \cite[Definition 1.3]{WaTaLu2026}.
A small additive error alone need not preserve these integers.

Margolis \cite[Proposition 4.14]{Ma2022Quasi} characterizes cobounded quasi-actions on quasi-geodesic spaces which are quasi-conjugate to actions on connected locally finite graphs.
Here each orbit in $B$ is bounded, so the action on $B$ cannot be cobounded.
We prescribe the countable set and the map to $B$ and seek a simultaneous approximation respecting the group law.

\subsection*{Formal verification}
The accompanying file \texttt{E020Lifting.lean} proves Theorem \ref{thm:main}, including the prescribed fixed point and the estimate for nets, the meagreness assertion of Theorem \ref{thm:large}, and the real-line case of Theorem \ref{thm:cost}.
The other assertions are proved only in the text.

\section{The criterion}\label{sec:main}

\begin{proof}[Proof of Theorem \ref{thm:main}]
    Clearly (b) implies (a).

    \emph{(a) implies (c).}
    We assume only that $F(X)$ is an $r$-net for some $r\ge0$, which holds with $r=1$ if $F(X)$ is dense.
    Let $v\in B$ and $\delta>0$, and choose $t>0$ satisfying $2r+b(\pi)\le t\delta$.
    Choose $x\in X$ with $\|F(x)-tv\|\le r$.
    Let $H$ be the stabilizer of $x$ for the action $\pi$.
    Its index is the cardinality of an orbit in $X$, so it is countable.
    For $h\in H$ we have $\|hF(x)-F(x)\|=\|hF(x)-F(\pi(h)x)\|\le b(\pi)$, and
    $$
        t\|hv-v\|\le2\|tv-F(x)\|+\|hF(x)-F(x)\|\le2r+b(\pi)\le t\delta .
    $$

    \emph{(c) implies (b).}
    We first construct a countable $\Gamma$-set which is mapped to $B$ almost equivariantly.
    Let $\eta>0$, let $\{v_i:i\ge1\}$ be a countable dense set of distinct vectors in $B$, and let $H_i$ be a subgroup from (c) for $v_i$ and $\delta=\eta/4$.
    The group $\Gamma$ acts by left translations on the countable set
    $$
        D=\{*\}\sqcup\bigsqcup_{i\ge1}\Gamma/H_i ,
    $$
    where the point $*$ is fixed.
    For each coset $p\in\Gamma/H_i$ we choose $\gamma_p\in p$, with $\gamma_{H_i}=1$.
    Put $\lambda(p)=\gamma_pv_i$ and $\lambda(*)=0$.
    For $g\in\Gamma$ and $p\in\Gamma/H_i$ we have $\gamma_{gp}^{-1}g\gamma_p\in H_i$, so
    \begin{equation}\label{eq:almost}
        \|\lambda(gp)-g\lambda(p)\|=\|v_i-\gamma_{gp}^{-1}g\gamma_pv_i\|\le\eta/4 .
    \end{equation}
    The image of $\lambda$ contains all $v_i$.
    So each ball of positive radius contains $\lambda(z)$ for infinitely many $z\in D$, and also $F(x)$ for infinitely many $x\in X$.
    Therefore we can construct a bijection $j:X\to D$ with
    \begin{equation}\label{eq:match}
        \|\lambda(j(x))-F(x)\|\le\eta/4\qquad(x\in X)
    \end{equation}
    by the usual back-and-forth argument.
    We enumerate both sets and match alternately the first free element of $X$ and the first free element of $D$ with a suitable free element of the other set.
    If $F(o)=0$, we start with $j(o)=*$.
    Then $\pi(g)x=j^{-1}(gj(x))$ is an action, and \eqref{eq:almost} and \eqref{eq:match} give $b(\pi)\le3\eta/4$.

    \emph{Nets.}
    Let $\dim B=\infty$, let $F(X)$ be an $r$-net with $r>0$, and assume (c).
    Fix $\eta>0$ and put $\delta=\eta/4$.
    Each closed ball of radius $2r+\delta$ contains $F(x)$ for infinitely many $x\in X$.
    Indeed, if the ball about $v$ contained only finitely many such images, let $M$ be the span of their differences from $v$.
    By Riesz's lemma there is a vector $w$ with $\|w\|=r+\delta$ and $\operatorname{dist}(w,M)>r$.
    An image $F(x)$ within $r$ of $v+w$ would lie in the ball about $v$ and satisfy $F(x)-v\in M$, a contradiction.

    Keep the same countable dense family and subgroups as in the dense case.
    In the matching argument we can now use $2r+\delta$ in place of $\eta/4$ in \eqref{eq:match}.
    Together with \eqref{eq:almost} this gives
    $$
        b(\pi)\le2(2r+\delta)+\delta=4r+3\eta/4<4r+\eta .
    $$
\end{proof}

If $B$ is finite-dimensional, then nets can be locally finite, and there are few lifts.

\begin{proposition}\label{prop:finite}
    Let $\dim B<\infty$, let $F(X)$ be an $r$-net, and assume that $\{x\in X:\|F(x)\|\le R\}$ is finite for every $R$.
    If $\Gamma$ has a lift to $(X,F)$, then $\Gamma$ is finite.
\end{proposition}

\begin{proof}
    For $x\in X$ we have $\|F(\pi(g)x)\|\le\|F(x)\|+b(\pi)$, so the orbits of $\pi$ are finite.
    Thus the first part of the proof of Theorem \ref{thm:main} gives (c) with subgroups of finite index.
    We apply this to the vectors of a basis and intersect the subgroups.
    Since the operator norm is controlled by the values on the basis, we obtain a finite index subgroup $H$ with $\|I-h\|\le1/2$ for all $h\in H$.
    Now
    $$
        \|I-h^2\|=\|2(I-h)-(I-h)^2\|\ge\tfrac32\|I-h\|.
    $$
    Iterated squaring gives $h=I$ for every $h\in H$.
    Hence $\Gamma$ is finite.
\end{proof}

Even a group of order two need not lift to a locally finite net.
Take $X=\Z_{\ge0}\cup\frac12\Z_{<0}$ in $\R$ with the inclusion map.
A permutation within $K$ of reflection would send the $2n$ points of $X\cap[-n,0)$ into $X\cap[-K,n+K]$.
The latter set has only $n+O_K(1)$ points.

For metric spaces it is natural to assume less about the action.
It is enough to control the distances uniformly.

\begin{corollary}\label{cor:metric}
    Let $(X,d)$ be a countable metric space, let $F:X\to B$ have dense image and satisfy \eqref{eq:rough}, and let $F(o)=0$.
    Let $\pi$ be an action of $\Gamma$ on $X$ which fixes $o$, such that $a(\pi)<\infty$ and for each $g\in\Gamma$ separately
    $$
        \sup_{x\in X}\|F(\pi(g)x)-gF(x)\|<\infty .
    $$
    Then $b(\pi)\le2(a(\pi)+2\varepsilon)$.
    In particular, $\Gamma$ is liftable.
\end{corollary}

\begin{proof}
    Fix $g\in\Gamma$ and $x_0\in X$, and let $\eta>0$.
    For $v\in B$ choose $x_v\in X$ with $\|F(x_v)-v\|\le\eta$, where $x_v=o$ for $v=0$ and $x_v=x_0$ for $v=F(x_0)$ if $F(x_0)\ne0$.
    Put $\Phi(v)=F(\pi(g)x_v)$.
    Then $\Phi(0)=0$, and by \eqref{eq:rough}
    $$
        \big|\|\Phi(u)-\Phi(v)\|-\|u-v\|\big|\le a(\pi)+2\varepsilon+2\eta .
    $$
    The map $\Phi$ is at a bounded distance from $g$, so its image is a net.
    By \cite[Theorem 3.5]{SeVa2003} there is a surjective linear isometry $U$ with $\|\Phi(v)-Uv\|\le2(a(\pi)+2\varepsilon+2\eta)$ for all $v$.
    The linear map $U-g$ is bounded on $B$ as a function, so $U=g$.
    For $v=F(x_0)\ne0$ we get the required estimate at $x_0$ after letting $\eta\to0$.
    If $F(x_0)=0$, then
    $$
        \|F(\pi(g)x_0)\|\le d(\pi(g)x_0,o)+\varepsilon\le d(x_0,o)+a(\pi)+\varepsilon\le a(\pi)+2\varepsilon ,
    $$
    which is stronger than the claim.
\end{proof}

\section{Polish groups and large orbits}\label{sec:polish}

We first deal with the effect of taking closures of subgroups of countable index.

\begin{proposition}\label{prop:rep}
    Let $G$ be a Polish group and let $\rho:G\to\Iso(B)$ be a homomorphism which is continuous for the strong operator topology.
    Then $\rho(G)$ is liftable if and only if for all $v\in B$ and $\delta>0$ there is an open subgroup $U\subset G$ with $\|\rho(u)v-v\|\le\delta$ for $u\in U$.
\end{proposition}

\begin{proof}
    An open subgroup $U$ of a separable group has countable index since the cosets are disjoint open sets.
    Thus $[\rho(G):\rho(U)]\le [G:U]\le\aleph_0$, which gives (c).
    Conversely, let $H$ be the subgroup of $\rho(G)$ from (c) for $v$ and $\delta$, and let $U$ be the closure of $\rho^{-1}(H)$ in $G$.
    By continuity $\|\rho(u)v-v\|\le\delta$ for $u\in U$.
    The group $G$ is a countable union of cosets of the closed subgroup $U$.
    By the Baire category theorem $U$ has nonempty interior, so it is open.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:polish}]
    First let $\pi$ be any lift, even with $F(X)$ only an $r$-net.
    The estimate in the proof of Theorem \ref{thm:main} shows that for every $v\in B$ and $\delta>0$ there is $x\in X$ with
    $$
        \pi(g)x=x\quad\Longrightarrow\quad\|gv-v\|\le\delta .
    $$
    Hence $\pi$ is injective.
    Taking finitely many vectors at a time shows that the inverse on $\pi(\Gamma)$ is continuous.
    If $\pi$ is continuous, the preimages of pointwise stabilizers of finite sets are open subgroups and form a neighbourhood base in $\Gamma$.

    Conversely, suppose that $\Gamma$ is non-archimedean.
    For each $i$ we can take $H_i$ in the proof of Theorem \ref{thm:main} open in $\Gamma$.
    Its index is countable since $\Gamma$ is second countable.
    The stabilizers on $D$ are conjugates of the $H_i$ or the whole group.
    Thus the resulting lifts are continuous and can have arbitrarily small error.

    If $\Gamma$ is closed, it is Polish.
    By Proposition \ref{prop:rep} applied to the inclusion, liftability gives an open subgroup moving any one prescribed vector by at most a given positive tolerance.
    Finite intersections show that $\Gamma$ is non-archimedean.

    Finally let $\pi$ be a continuous lift of this closed group and let $\pi(g_n)\to p$ in $\operatorname{Sym}(X)$.
    For each $x$ the points $\pi(g_n)x$ are eventually constant.
    Applying the first estimate to $g_m^{-1}g_n$ shows that $(g_nv)$ is Cauchy for every $v$.
    The same argument applies to $(g_n^{-1}v)$ since $\pi(g_n)^{-1}\to p^{-1}$.
    The two pointwise limits are linear isometries inverse to each other, as all operators have norm one.
    Thus $g_n$ converges strongly to some $g\in\Gamma$, and $p=\pi(g)$.
\end{proof}

Closedness matters here.
The group of rotations of $\R^2$ through rational multiples of $2\pi$ is countable and hence liftable.
Every open subgroup is relatively closed and its closure in the circle contains a neighbourhood of the identity by density.
The circle is connected, so that closure is the whole circle and the open subgroup is the whole rotation group of rational angles.
Consequently this group has no continuous lift.

\begin{corollary}\label{cor:lc}
    Let $\rho$ be as in Proposition \ref{prop:rep}.
    \begin{enumerate}
        \item[(a)] If $G$ is connected and $\rho(G)$ is liftable, then $\rho$ is trivial.
        \item[(b)] If $G$ is locally compact, then $\rho(G)$ is liftable if and only if $\rho$ is trivial on the connected component of the identity.
    \end{enumerate}
\end{corollary}

\begin{proof}
    Every open subgroup contains the connected component $G_0$ of the identity.
    So if $\rho(G)$ is liftable, then $\|\rho(g)v-v\|\le\delta$ for all $g\in G_0$, $v\in B$ and $\delta>0$.
    This gives (a) and one direction of (b).
    If $G$ is locally compact and $\rho$ is trivial on $G_0$, we may replace $G$ by $G/G_0$.
    This quotient is locally compact and totally disconnected since the quotient map is open with connected fibres.
    By van Dantzig's theorem it has a base of compact open subgroups at the identity.
    Indeed, every identity neighbourhood contains a compact open neighbourhood $V$, by taking a clopen set inside a compact totally disconnected neighbourhood.
    By compactness there is a symmetric identity neighbourhood $U$ with $UV\subset V$.
    The subgroup $\{g:gV=V\}$ then contains $U$ and is contained in $V$.
    It is open and closed, hence compact.
    Pulling back these subgroups gives the condition of Proposition \ref{prop:rep}.
\end{proof}

\begin{example}
    We describe $\Iso(B)$ for some real spaces.
    \begin{enumerate}
        \item[(a)] For $B=\ell^p$ with $1\le p<\infty$, $p\ne2$, and for $B=c_0$, all isometries permute the vectors $\pm e_i$ of the standard basis.
            The pointwise stabilizers of finite sets of these vectors form a neighbourhood base since distinct signed basis vectors are uniformly separated and their span is dense.
            So $\Iso(B)$ is liftable.
            For $B=\ell^2$ it is not, by Theorem \ref{thm:large}.
        \item[(b)] Let $B=C(K)$ for a compact metrizable space $K$.
            By the Banach--Stone theorem an isometry has the form $Tf=u\cdot(f\circ\varphi^{-1})$ with $\varphi\in\Homeo(K)$ and a continuous function $u:K\to\{\pm1\}$.
            If $\|T1-1\|<2$, then $u=1$.
            Uniform convergence of the homeomorphisms to the identity gives strong convergence of the corresponding operators by uniform continuity.
            Conversely, testing the operators on distance functions to the points of a finite net in $K$ gives uniform convergence to the identity.
            Thus $\Homeo(K)$ with the uniform topology is an open subgroup of $\Iso(B)$, and $\Iso(C(K))$ is liftable if and only if $\Homeo(K)$ is non-archimedean.
            For zero-dimensional $K$ the subgroups preserving each member of a finite clopen partition form such a base, since the mesh can be made arbitrarily small.
            It does not hold for $K=[0,1]$, since $\Homeo([0,1])$ contains a nontrivial connected subgroup.
        \item[(c)] Let $B=L^p[0,1]$ with $1\le p<\infty$.
            Unit vectors $f,g$ which are nonzero almost everywhere lie in one orbit.
            Indeed, the distribution functions of $|f|^pdt$ and $|g|^pdt$ are increasing homeomorphisms of $[0,1]$.
            Composing the first with the inverse of the second gives a homeomorphism $\varphi$ carrying the first measure to the second.
            Both measures are equivalent to Lebesgue measure, and change of variables gives a surjective linear isometry
            $$
                Tu=g\cdot\big((u/f)\circ\varphi^{-1}\big),\qquad Tf=g .
            $$
            Such vectors form a dense $G_\delta$ set in the unit sphere.
            Indeed, the continuous functions $f\mapsto\int_0^1\min\{n|f|,1\}\,dt$ increase to the measure of $\{f\ne0\}$.
            For density, subtract a small constant avoiding the countably many levels of positive measure and normalize.
            By Theorem \ref{thm:large} the group $\Iso(B)$ is not liftable.
        \item[(d)] Let $B$ be the Gurarij space.
            By a result of Lusky \cite{Lus1976} the isometry group acts transitively on the smooth points of the unit sphere, a dense $G_\delta$ set, see also \cite[p.~112]{LiOlSt1978}.
            Again $\Iso(B)$ is not liftable.
        \item[(e)] If $B$ is a complex space, regarded as a real one, then no group which contains all multiplications by complex numbers of modulus one is liftable, by Corollary \ref{cor:lc}(a) for the circle group.
    \end{enumerate}
\end{example}

The orbit argument below is related to the characterization of almost transitivity by an orbit whose closure has interior \cite[Proposition 2.8]{BeRo2002}.
We apply it to a subgroup of countable index, which need not be closed.

\begin{proof}[Proof of Theorem \ref{thm:large}]
    Let $S$ be the unit sphere and let $\Gamma v$ be nonmeager in $S$ for some $v\in S$.
    Suppose that $\Gamma$ is liftable, and let $H$ be a subgroup of countable index with $\|hv-v\|\le1/2$ for $h\in H$.
    We write $\Gamma v$ as a countable union of sets $g_iHv$.
    One of them is not nowhere dense, so the closure $C$ of $Hv$ in $S$ has nonempty interior $V$ relative to $S$.

    We show that $C$ is open.
    For $w\in C$ we have $v\in\overline{Hw}$, because $\|hv-w\|=\|v-h^{-1}w\|$.
    So $\overline{Hw}=C$, and the orbit $Hw$ meets $V$.
    Since $C$ is $H$-invariant, $V$ is $H$-invariant as well, and hence $w\in V$.

    Thus $C$ is open and closed in $S$.
    The sphere $S$ is connected, because $\dim B\ge2$.
    So $C=S$, which is impossible since $\|w-v\|\le1/2$ for $w\in C$.
\end{proof}

\section{Countable invariant sets}\label{sec:fixed}

\begin{proof}[Proof of Theorem \ref{thm:fixed}]
    Suppose first that there is a countable dense invariant set.
    If $w$ belongs to this set, $\|w-v\|\le\delta/2$ and $H$ is the stabilizer of $w$, then $H$ has countable index and $\|hv-v\|\le2\|v-w\|\le\delta$ for $h\in H$.

    Conversely, assume that $\Gamma$ is liftable.
    Let $v\in B$ and $\delta>0$, and let $H$ be the subgroup from (c).
    We claim that there is a vector $w$ fixed by $H$ with $\|w-v\|\le\delta$.

    Every reflexive space is $L$-embedded with $E=0$.
    We may therefore apply \cite[Theorem A]{BaGeMo2012} to the bounded set $Hv$ in both cases.
    There is a vector $w$ fixed by all isometries which preserve $Hv$, and it can be chosen so that it minimizes $\sup_{h\in H}\|w-hv\|$ over all $w\in B$.
    For $w=v$ the supremum is at most $\delta$, so the same holds for the minimizer.
    Since $v\in Hv$, we get $\|w-v\|\le\delta$.

    The orbit $\Gamma w$ is countable, because the stabilizer of $w$ contains $H$.
    So the vectors with countable orbits are dense in $B$.
    The union of the orbits of countably many such vectors, chosen dense in $B$, is the required set.
\end{proof}

The proof shows that in these spaces every lift can be replaced by an exact invariant set.
We now show that this is not true in general.

\begin{example}\label{ex:rows}
    Let $J=\N\times\Z$ with $\N=\{1,2,\dots\}$, and let $u\in\ell^\infty(J)$ be the function with $u(i,j)=2^{-i}$ for $j\ge0$ and $u(i,j)=0$ for $j<0$.
    Let $B=c_0(J)+\R u$ with the supremum norm.
    Since $u\notin c_0(J)$, this is a closed separable subspace of $\ell^\infty(J)$ isomorphic to $c_0(J)\oplus\R$ and hence to $c_0$.
    The group $\Gamma=\Z^{\N}$ acts on $\ell^\infty(J)$ by shifting the rows,
    $$
        (gv)(i,j)=v(i,j-g_i).
    $$
    In the row $i$ the function $gu-u$ has finite support and is bounded by $2^{-i}$.
    So $gu-u\in c_0(J)$, and $\Gamma$ is a group of isometries of $B$.

    \emph{The group $\Gamma$ is liftable.}
    Let $v\in B$.
    The supremum norms of the rows of $v$ converge to $0$.
    The subgroup $H_n=\{g:g_i=0\text{ for }i\le n\}$ has countable index, and $\|hv-v\|\le2\sup_{i>n,\,j}|v(i,j)|$ for $h\in H_n$.
    This gives (c).

    \emph{There is no countable dense invariant set.}
    Let $v=c+tu$ with $c\in c_0(J)$ and $t\ne0$.
    In each row $v(i,j)$ converges to $0$ as $j\to-\infty$ and to $2^{-i}t\ne0$ as $j\to\infty$, so no row has a nonzero period.
    The stabilizer of $v$ is trivial and the orbit of $v$ is uncountable.
    Hence all vectors with countable orbits lie in the closed hyperplane $c_0(J)$.
\end{example}

\section{The error in the distances}\label{sec:cost}

We give two constructions.
On the line the metric makes negative unit intervals small far from zero.
In the plane we can keep all distinct points at distance at least one.

\begin{proof}[Proof of Theorem \ref{thm:cost} on the line]
    Take $X=\mathbb Q$ and set $s(x)=1/(1+|x|)$.
    Define
    $$
        (c(x),w(x))=
        \begin{cases}
            (x,1/2),& x\ge0,\\
            (-\lfloor -x\rfloor-1/2,0),&x<0 .
        \end{cases}
    $$
    Put $d(x,x)=0$ and, for $x\ne y$, let
    $$
        d(x,y)=\max\big\{|c(x)-c(y)|+w(x)+w(y),s(x),s(y)\big\}.
    $$
    The first entry, set equal to zero on the diagonal, is a pseudometric by the triangle inequality and nonnegativity of $w$.
    The maximum of the other two entries, again with zero diagonal, is an ultrametric.
    Hence $d$ is a metric.
    Since $|c(x)-x|+w(x)\le1/2$ and $0<s(x)\le1$, we have
    $$
        |x-y|-1\le d(x,y)\le |x-y|+1 .
    $$
    The upper bound is attained for any two distinct nonnegative points.

    Suppose that $|f(x)+x|\le K$ for all $x\in X$.
    For an integer $k>\max\{K,1\}$ take $m=3k^2$ and
    $$
        x_i=2k+i(1-1/k),\qquad 0\le i\le m .
    $$
    As $x_0=2k$ and $x_m=m-k$, we have $k<-f(x_i)<m$.
    Two distinct indices $i,j$ therefore give the same integer $\lfloor -f(x_i)\rfloor=\lfloor -f(x_j)\rfloor$.
    Their images have equal centres, so
    $$
        d(f(x_i),f(x_j))\le1/k,\qquad d(x_i,x_j)\ge2-1/k .
    $$
    This also covers coincident images.
    The loss is at least $2-2/k$, and $k$ is arbitrarily large.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:cost} in the plane]
    \emph{Construction.}
    For $n\ge3$ let $P_n$ be the set of vertices $p_0,\dots,p_{n-1}$ of a regular $n$-gon with side $s_n=n^2$, in cyclic order.
    We place these polygons in the plane so that they lie in pairwise disjoint disks contained in the half-plane $\{x_1\ge1\}$, and so that $P_n\subset\{x_1\ge2n^2\}$.
    Let $X$ be a countable dense set in $\R^2$ which contains all $P_n$ and satisfies $X=-X$.
    The pairs of neighbouring vertices of each $P_n$ are called short edges.
    We give the weight $s_n-1$ to a short edge of $P_n$, and the weight $|x-y|+1$ to every other pair of distinct points $x,y\in X$.
    Let $d(x,y)$ be the infimum of the weights of finite paths from $x$ to $y$ in the complete graph on $X$.

    \emph{Estimates.}
    Let $x\ne y$.
    Clearly $d(x,y)\le|x-y|+1$.
    We claim that
    \begin{equation}\label{eq:run}
        k(s_n-1)\ge|p-q|-1
    \end{equation}
    if $p,q\in P_n$ are joined by $k\ge1$ consecutive short edges.
    The chord spanning two consecutive sides has length $2s_n\cos(\pi/n)$, and
    $$
        2s_n-2s_n\cos\frac\pi n=4n^2\sin^2\frac{\pi}{2n}\ge4 ,
    $$
    since $\sin t\ge2t/\pi$ on $[0,\pi/2]$.
    We group the edges in $\lfloor k/2\rfloor$ pairs and get $|p-q|\le ks_n-4\lfloor k/2\rfloor\le ks_n-(k-1)$, which is \eqref{eq:run}.

    All edge weights are positive, so we may erase loops and consider paths without repeated vertices.
    We divide it into maximal runs of consecutive short edges and the remaining edges.
    Each run lies in one polygon and goes around it in one direction.
    If there are $m$ runs, there are at least $m-1$ remaining edges.
    By \eqref{eq:run} the weight of the path is at least $|x-y|-m+(m-1)=|x-y|-1$.
    So $d(x,y)\ge|x-y|-1$.
    The weight of a path which contains a remaining edge is at least $1$, and the weight of other paths is at least $8$.
    Thus $d(x,y)\ge1$, and $d$ is a metric.

    \emph{Lower bound.}
    Let $f:X\to X$ satisfy $|f(x)+x|\le K$ and $|d(f(x),f(y))-d(x,y)|\le a$ for all $x,y\in X$.
    Fix a large $n$, let $p_0,\dots,p_{n-1}$ be the vertices of $P_n$ with indices modulo $n$, and let $s=n^2$ and $q_i=f(p_i)$.
    We first check that
    \begin{equation}\label{eq:out}
        d(q_i,q_{i+1})=|q_i-q_{i+1}|+1 .
    \end{equation}
    We have $s-2K\le|q_i-q_{i+1}|\le s+2K$, and both points lie in the half-plane $\{x_1\le-2n^2+K\}$.
    A path from $q_i$ to $q_{i+1}$ which contains a short edge passes through a point $p$ with $x_1\ge1$.
    By the estimates above its weight is at least
    $$
        |q_i-p|+|p-q_{i+1}|-2\ge2(2n^2-K)-2 ,
    $$
    which is greater than $s+2K+1$ for large $n$.
    A path without short edges has weight at least $|q_i-q_{i+1}|+1$.
    This proves \eqref{eq:out}.

    Since $d(p_i,p_{i+1})=s-1$ by the direct edge and the lower bound, it follows that
    \begin{equation}\label{eq:step}
        |q_{i+1}-q_i|\le s-2+a .
    \end{equation}
    Let $e_i=q_i+p_i$, so $|e_i|\le K$, and let $\tau_i=(p_{i+1}-p_i)/s$.
    Then
    $$
        |q_{i+1}-q_i|\ge-\langle q_{i+1}-q_i,\tau_i\rangle=s-\langle e_{i+1}-e_i,\tau_i\rangle .
    $$
    We sum over $i$ modulo $n$.
    Summation by parts gives
    $$
        \sum_i\langle e_{i+1}-e_i,\tau_i\rangle=\sum_i\langle e_i,\tau_{i-1}-\tau_i\rangle\le nK\cdot2\sin\frac\pi n\le2\pi K .
    $$
    With \eqref{eq:step} we get $ns-2\pi K\le n(s-2+a)$, that is, $a\ge2-2\pi K/n$.
    Letting $n\to\infty$ we obtain $a\ge2$.
\end{proof}

For invariant metrics on abelian groups the upper bound can be improved.

\begin{proposition}\label{prop:abelian}
    Let $X$ be a countable abelian group with an invariant metric $d$, and let $F:X\to B$ be a homomorphism with dense image which satisfies \eqref{eq:rough}.
    If $\Gamma\subset\Iso(B)$ is liftable, then $\inf_\pi a(\pi)\le\varepsilon$, where $\pi$ runs over all lifts to $(X,F)$.
    The constant $1$ in this estimate is optimal, already for a group of order two on the Euclidean plane.
\end{proposition}

\begin{proof}
    Let $x\in X$ and $n\ge1$.
    Then $n\|F(x)\|\le d(nx,0)+\varepsilon\le n\,d(x,0)+\varepsilon$, and $\|F(x)\|\le d(x,0)$.
    By invariance
    $$
        0\le d(x,y)-\|F(x)-F(y)\|\le\varepsilon\qquad(x,y\in X).
    $$
    So a lift with $b(\pi)<\eta$ satisfies $a(\pi)<\varepsilon+2\eta$.

    For equality let $A=\Z[1/2]$, $X=A^2\subset\R^2$, $\varepsilon>0$ and
    $$
        d(x,y)=|x-y|+\varepsilon\mathbf 1_{x_1\ne y_1}.
    $$
    This sum of the Euclidean metric and a translation invariant pseudometric is an invariant metric, and the inclusion $F$ satisfies \eqref{eq:rough}.
    Let $\Gamma$ be generated by $R(x_1,x_2)=(x_2,x_1)$.
    The coordinate swap gives a lift $\pi$ with $b(\pi)=0$ and $a(\pi)=\varepsilon$, the latter witnessed by $(0,0)$ and $(0,1)$.

    Suppose that $a(\pi)=c<\varepsilon$ and put $f=\pi(R)$.
    If $x\ne y$, $x_1=y_1$ and $|x-y|<\varepsilon-c$, then
    $$
        d(f(x),f(y))\le|x-y|+c<\varepsilon ,
    $$
    so $f(x)$ and $f(y)$ have the same first coordinate.
    Any two points of $X$ on a vertical line can be joined by a finite chain of points of $X$ on this line with steps shorter than $\varepsilon-c$.
    Hence the first coordinate of $f(0,n)$ does not depend on $n\in\N$.
    But the first coordinate of $R(0,n)$ is $n$, so $f$ is not at a bounded distance from $R$, a contradiction.
\end{proof}

\end{document}